\documentclass[a4paper,11pt]{article}
\usepackage[margin=28mm,top=28mm,bottom=28mm,headheight=15pt,headsep=15pt,footskip=28pt]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{RGB}{22,55,77}
\definecolor{link}{RGB}{10,80,112}
\usepackage[unicode,colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  bookmarksnumbered=true,pdfdisplaydoctitle=true,
  pdftitle={A product bound for the heights of two multiplicatively independent algebraic numbers},
  pdfauthor={shou},
  pdfkeywords={Weil height, Lehmer problem, algebraic tori, interpolation determinants, Mahler measure},
  pdfsubject={Number theory. Preprint, 14 December 2026}]{hyperref}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}

\newcommand{\cO}{\mathcal O}
\newcommand{\Gm}{\mathbb G_{\mathrm m}}
\newcommand{\Qa}{\Q^{\mathrm{ab}}}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rk}{rk}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{ink}\LARGE\bfseries A product bound for the heights of two\\[3pt]
multiplicatively independent algebraic numbers\par}
\medskip
{\large shou\par}
\smallskip
{\small Preprint\enspace$\cdot$\enspace 14 December 2026\enspace$\cdot$\enspace
\hyperlink{ai-use}{Acknowledgment and AI disclosure}}
\end{center}
\begin{abstract}
Let $\alpha$ and $\beta$ be multiplicatively independent algebraic
numbers, and put $d=[\Q(\alpha,\beta):\Q]$. We prove that
$d\,h(\alpha)h(\beta)\gg(\log\log d/\log d)^8$ for large $d$, where $h$
is the absolute logarithmic Weil height. The bound is uniform in the
ratio of the heights. When simultaneous interpolation fails at
$P=(\alpha,\beta)$ and at powers of $P$ with prime exponents,
we find a curve containing many of those powers.
We construct a multiple of its defining polynomial in $\Z[X,Y]$
and control both its coefficients and its order of vanishing at $P$.
Shifting its Taylor expansion reduces the cost of differentiation in
a second interpolation determinant. For a non-torsion curve of degree
$\omega$ in the two-dimensional torus, irreducible over $\Q$, we deduce
$\omega h(1:\alpha:\beta)\gg(\log\log\omega/\log\omega)^5$ for every
non-torsion point $(\alpha,\beta)$ on the curve and all sufficiently
large $\omega$.
\end{abstract}

\section{Introduction}\label{sec:intro}
For a single algebraic number of degree $d$ that is neither zero nor a
root of unity, Dobrowolski's theorem \cite{Dob} bounds its height from
below by a constant times $d^{-1}(\log\log d/\log d)^3$ for large $d$.
The higher-dimensional Lehmer problem of Amoroso and David \cite{AD}
asks, in its product form for two numbers, whether
$d\,h(\alpha)h(\beta)$ is bounded away from zero under multiplicative
independence. Here $d$ is the degree of the field generated by the
\emph{pair}. Applying the one-variable theorem twice can cost two
factors of this degree.

\begin{mainthm}\label{thm:product}
Let $\alpha,\beta\in\overline{\Q}^{\times}$ be multiplicatively
independent, so $\alpha^i\beta^j=1$ for integers $i,j$ implies
$i=j=0$. Put $d=[\Q(\alpha,\beta):\Q]$. For all sufficiently large $d$,
\begin{equation}\label{eq:main}
 d\,h(\alpha)h(\beta)\gg
 \left(\frac{\log\log d}{\log d}\right)^8 .
\end{equation}
The implied constant and the threshold are absolute.
\end{mainthm}

Applying Pontreau's Corollaire~I.1 \cite{Pon} to the transposition
of the two coordinates and squaring his explicit lower bound for
the geometric mean gives
\[
 d\,h(\alpha)h(\beta)\ge
 4\cdot10^{-42}\bigl(\log(3d)\bigr)^{-26}
\]
for independent pairs. The general product bound of Amoroso and Viada
\cite[Corollary~1.6]{AV} has logarithmic exponent $36$ in dimension
two. The improvement in \eqref{eq:main} concerns the asymptotic
order. We give no numerical values for the absolute constants or
thresholds in either theorem.

For $P=(\alpha,\beta)$ write $h_P=h(1:\alpha:\beta)$. A point of
$\Gm^2$ is torsion if both coordinates are roots of unity. A curve
irreducible over $\Q$ is torsion if its geometric components are
translates of subtori by torsion points.

\begin{mainthm}\label{thm:curve}
Let $C\in\Z[X,Y]$ be primitive and irreducible over $\Q$, of total
degree $\omega$ and partial degrees $u=\deg_X C$, $w=\deg_Y C$.
Suppose its zero set in
$\Gm^2$ is a non-torsion curve. For every non-torsion algebraic point
$P=(\alpha,\beta)$ on this curve and all sufficiently large $\omega$,
\begin{equation}\label{eq:curvemain}
 2\omega h_P\ \ge\ u h(\alpha)+w h(\beta)
       \ \gg\ \left(\frac{\log\log\omega}{\log\omega}\right)^5 ,
\end{equation}
where the implied constant and the threshold for $\omega$ are
independent of both $C$ and $P$.
\end{mainthm}

This includes points with multiplicatively dependent coordinates.
The weights retain the separate degrees even if one is much smaller
than the other. Under the same geometric hypotheses Pontreau
\cite[Th\'eor\`eme~2]{Pon} obtains a lower bound for $\omega h_P$
of order $(\log\log\omega)^{11}/(\log\omega)^{13}$. In this dimension
the general pointwise estimate of Amoroso and Viada
\cite[Theorem~1.1]{AV} has logarithmic exponent $18$.

The \emph{essential minimum} is the infimum of the real numbers $t$
for which the points of height at most $t$ are Zariski dense. On a
geometrically irreducible curve this allows finitely many exceptional
points below any smaller threshold. For such a curve of degree
$\omega$ in $\Gm^2$ which is not a translate of a subtorus,
Amoroso and David \cite[Theorem~1.5]{ADess} give a lower bound of order
$(\log\log\omega)^4/(\omega(\log\omega)^5)$ for the essential minimum.
See also \cite[Corollary~1.5]{AV} for a bound with logarithmic
exponent $6$ in codimension one in $\Gm^2$.
The bound in \eqref{eq:curvemain} applies to each non-torsion point.

\subsection*{Comparison with the curve estimate of Pontreau}
Retaining the iterated logarithms in Pontreau's Th\'eor\`eme~2 gives
\[
  d\,h(\alpha)h(\beta)\gg
  (\log\log d)^{22}/(\log d)^{26}
\]
under the hypotheses of Theorem~\ref{thm:product}.
Indeed, suppose $h_1=h(\alpha)\le h_2=h(\beta)$ and $dh_1h_2\le1$.
Choose $m=\lceil h_2/h_1\rceil$ and $\gamma^m=\beta$.
Dobrowolski's theorem gives
$m\le 2/(d h_1^2)\ll d(\log d)^6$.
The pair $(\alpha,\gamma)$ is independent and has degree at most $md$.
For $W=\lfloor 2\sqrt{md}\rfloor$ there are $\binom{W+2}{2}>md$
monomials of degree at most $W$, so their values satisfy a nontrivial
rational relation. Take an irreducible factor over $\Q$ through the
pair and denote its degree by $v$. Independence excludes a torsion
curve. Pontreau uses $\max(v,16)$ in the logarithms, giving a uniform
positive lower bound for bounded $v$. For large $v$ use eventual
monotonicity, $v\le W$ and $\log W\asymp\log d$. We obtain
\[
  2h_1\ge h(1:\alpha:\gamma)
      \gg \frac{(\log\log d)^{11}}{\sqrt{md}\,(\log d)^{13}} .
\]
Squaring and using $m h_1\le 2h_2$ gives the stated comparison.

\subsection*{How the two determinants interact}
The proof combines the interpolation determinant method (see, for
instance, Laurent \cite{Lau}) with the Frobenius congruences of
Dobrowolski's method. The key issue is to retain local divisibility
while reducing the size of the determinant at the infinite places.

Write $R=\log d/\log\log d$. In a hypothetical counterexample to
\eqref{eq:main} one can choose a rectangle of monomials of area much
larger than $dR^4$ and weighted degree $o(R^{-2})$.
The first determinant rules out interpolation of the Taylor
coefficients of order $<\lfloor R\rfloor$ at $P$ together with the
values at $P^p=(\alpha^p,\beta^p)$ for about $R^3$ primes $p$.
This failure of interpolation yields an irreducible curve. Lemma~\ref{lem:rectangle} pairs a bidegree
B\'ezout bound with a lower bound for the length of a quotient where
interpolation fails. Together these give a lower bound, in terms of
$u,w$, for the number of powers on the curve.

If this number is $O(R^2)$ along a subsequence, a sparse polynomial
and a lower bound of Amoroso \cite{Amo} for the Mahler measure give
a contradiction. We can therefore select $s$ powers on the curve with
$s/R^2\to\infty$. Here we use Proposition~\ref{prop:multiple}
twice. A first multiple $G_0$, obtained from the selected powers
alone, allows us to prove that the curve contains $P$. Only then
can we choose a multiple $G$ satisfying
\[
 \ord_P G+\frac{\log\|G\|_1}{\log d}
       \ll 1+\sqrt{uw/d}=o(s/R^2).
\]
In Lemma~\ref{lem:determinant} we insert shifted Taylor expansions of
$G$ as columns. They satisfy the same finite-place congruences as
ordinary evaluation columns. Their shifts cancel most of the
archimedean cost of the Taylor rows. This makes a second determinant
effective with only $s$ powers. Section~\ref{sec:proof} gives the
argument. In Section~\ref{sec:curve} a degree estimate transfers
Theorem~\ref{thm:product} to curves in the independent case. Only the
dependent case uses a relative height estimate.

\subsection*{Conventions}
All logarithms are natural. For a number field $K$ of degree $d$ we
normalize the finite absolute values to extend $|p|_p=p^{-1}$.
Writing $d_v=[K_v:\Q_p]$ for $v\mid p$, we use
\[
 d\,h(x)=\sum_{\sigma:K\hookrightarrow\C}\log\max(1,|\sigma x|)
    +\sum_{v\ \mathrm{finite}}d_v\log\max(1,|x|_v).
\]
For $h_P$ the maxima include both coordinates. Thus
$\max(h(\alpha),h(\beta))\le h_P\le h(\alpha)+h(\beta)$.
Unless otherwise stated $K=\Q(P)$, $h_1=h(\alpha)$ and $h_2=h(\beta)$.
We use $R_x=\log x/\log\log x$ for sufficiently large $x$.
In particular, if $0\ne\eta$ is not a root of unity and
$e=[\Q(\eta):\Q]\le x$, then
\begin{equation}\label{eq:dob}
 e\,h(\eta)\gg R_x^{-3}.
\end{equation}
This follows from \cite{Dob} by eventual monotonicity, with bounded
degrees covered by Northcott's finiteness theorem and Kronecker's
theorem. All partial degrees refer to ordinary polynomials. We use
Laurent monomials only on the torus.

\section{Rectangular interpolation and common curves}\label{sec:geometry}

Let \(Z=\Q[X,Y]/I\) be a finite-dimensional algebra and write
\(|Z|=\dim_{\Q}Z\). For positive integers \(n,a\), let \(D(n,a;Z)\)
be the codimension in \(Z\) of the image of
\[
  V(n,a)=\langle X^iY^j\mid 0\le i<n,\ 0\le j<a\rangle_{\Q}.
\]
Thus \(n,a\) count the allowed exponents. The corresponding upper
bounds on the partial degrees are \(n-1,a-1\).
When \(D(n,a;Z)>0\), we will find a curve common to all relations
of sufficiently small bidegree, provided the rectangle is large
enough relative to \(|Z|\).
For a nonconstant irreducible \(C\in\Q[X,Y]\), put
\(u=\deg_X C\), \(w=\deg_Y C\) and \(Z_C=Z/(C)\).
The next lemma pairs a bidegree form of B\'ezout's upper bound with
a lower bound on the length required for interpolation to fail on \(C\).

\begin{lemma}\label{lem:rectangle}
If \(n\ge u\) and \(a\ge w\), then
\[
 D(n,a;Z_C)>0 \quad\Longrightarrow\quad
 |Z_C|\ge \max(nw,au)-2uw.
\]
For every nonzero \(G\in I\) with \(C\nmid G\), one has
\[
 |Z_C|\le w\deg_X G+u\deg_Y G.
\]
\end{lemma}

\begin{proof}
Write \(A=Z_C\) and suppose \(A\ne0\). We first treat \(w>0\).

\emph{Choice of coordinates.}
Let \(\xi\) run over the eigenvalues of multiplication by \(X\) on
\(A\otimes_{\Q}\C\). Since \(C\) is primitive in \(\Q[X][Y]\),
no \(C(\xi,Y)\) vanishes identically. Choose \(\eta\in\Q\) with
\(C(\xi,\eta)\ne0\) for every \(\xi\). Then \(Y-\eta\) is a unit in
\(A\), since it lies in no maximal ideal after extension to \(\C\).
The coordinates \(X,U=(Y-\eta)^{-1}\) still generate \(A\), as the
inverse of a unit in a finite-dimensional algebra is a polynomial in it.

For a polynomial \(F\) of \(Y\)-degree \(r\), set
\(\widetilde F=U^r F(X,\eta+1/U)\).
The coefficient of \(U^w\) in \(\widetilde C\) is \(C(X,\eta)\),
and its constant term in \(U\) is the nonzero leading coefficient
of \(C\) in \(Y\). The substitution identifies the rings obtained
by inverting \(Y-\eta\) and \(U\), respectively. Since \(C\) is
not associated to \(Y-\eta\) and \(U\nmid\widetilde C\), it follows
that \(\widetilde C\) is irreducible and
\(\widetilde C\nmid\widetilde G\) whenever \(C\nmid G\).
The transformation preserves \(X\)-degrees and cannot increase
the other degree. On the whole rectangle we use the same multiplier
\(U^{a-1}\) for every monomial. This gives an invertible change of
basis and multiplies the image in \(A\) by a unit.
Thus we may assume from the outset that the leading coefficient
\(c_w(X)\) of \(C\) in \(Y\) is nonzero at each \(\xi\).

\emph{Upper bound.}
Let \(R_\xi=\C[[X-\xi]]\). The algebra \(R_\xi[Y]/(C)\) is free
of rank \(w\) since \(c_w(X)\) is a unit there. Multiplication by
\(G\) on this module has determinant
\(c_w(X)^{-\deg_Y G}\operatorname{Res}_Y(C,G)\).
The resultant is nonzero by irreducibility over \(\Q(X)\), even
if \(C\) splits over \(\C(X)\). Diagonalization over the discrete valuation ring
\(R_\xi\) shows that the cokernel has complex dimension equal to the
order of this resultant at \(\xi\). It maps onto the generalized
\(\xi\)-eigenspace of \(X\) in \(A\otimes_{\Q}\C\), since \(X-\xi\)
is nilpotent there and both equations vanish. Summing gives
\[
 |A|\le \deg_X\operatorname{Res}_Y(C,G)
       \le w\deg_X G+u\deg_Y G,
\]
where the last bound follows by expanding the Sylvester determinant.

\emph{Lower bound.}
Suppose \(D(n,a;A)>0\). Write \(X',Y'\) for the coordinates in \(A\)
and \(\chi\) for the characteristic polynomial of multiplication by
\(X'\), of degree \(N=|A|\). As \(c_w\) is invertible modulo \(\chi\),
\(T=\Q[X,Y]/(\chi,C)\) is free over \(\Q[X]/(\chi)\) with basis
\(1,Y,\ldots,Y^{w-1}\). In particular, \(|T|=Nw\).
Choose a nonzero rational linear functional \(\lambda\) on \(A\)
annihilating the image of the rectangle. For \(H\in A\) form
\[
 B_H(X,Y)=\lambda\left(H\Psi(X)
     \frac{C(X,Y)-C(X,Y')}{Y-Y'}\right),\qquad
 \Psi(X)=\frac{\chi(X)-\chi(X')}{X-X'},
\]
where \(\lambda\) acts on the coefficients in \(A\).
In \(A\otimes_{\Q} T\) we have \((X-X')\Psi(X)=0\) since
\(\chi(X)=\chi(X')=0\). Hence \(B_{X'H}=XB_H\) in \(T\).
Likewise
\[
 YB_H-B_{Y'H}=\lambda\bigl(H\Psi(X)(C(X,Y)-C(X,Y'))\bigr)=0
 \quad\text{in }T,
\]
because the factor \(\Psi(X)\) lets us replace \(C(X,Y')\) by
\(C(X',Y')=0\). As \(X',Y'\) generate \(A\), the map
\(H\mapsto B_H\bmod(\chi,C)\) has image \(BT\), where \(B=B_1\).

If \(B=0\) in \(T\), every \(B_H\) has all coefficients in \(Y\)
divisible by \(\chi\), as \(\deg_Y B_H<w\). In particular,
\[
 [Y^{w-1}]B_H=c_w(X)\lambda(H\Psi(X))\equiv0\pmod{\chi}.
\]
Cancelling the unit \(c_w\) shows that \(\lambda(H\Psi(X))\) is
divisible by \(\chi\). Its degree is \(<N\), so it vanishes.
Its coefficient of \(X^{N-1}\) is \(\lambda(H)\), contradicting our
choice of \(\lambda\).

The coefficient of \(X^{N-1-j}\) in \(\Psi(X)\) is a polynomial
of degree \(j\) in \(X'\). The divided difference of \(C\) has
degree \(<w\le a\) in \(Y'\) and degree at most \(u\) in \(X\).
Thus for \(H=1\) all terms with
\(j<n\) disappear, giving \(\deg_X B\le u+N-1-n\).
As \(B\ne0\) in \(T\), we have \(C\nmid B\). Apply the upper bound
with \(Z=T/BT\) and \(G=B\). This algebra is finite-dimensional
and \(Z_C=Z\) since \(C\) already vanishes in \(T\).
Using \(\dim_{\Q}BT\le |A|\), we obtain
\[
  Nw-|A|\le \dim_{\Q}T/BT
       \le w(u+N-1-n)+u(w-1).
\]
This gives \(|A|\ge nw+u+w-2uw\). Interchanging the original variables
when \(u>0\) gives \(|A|\ge au+u+w-2uw\) and also proves the upper bound
when \(w=0\).
\end{proof}

\begin{proposition}\label{prop:extract}
Suppose \(na\ge400|Z|\) and \(D(n,a;Z)>0\). There is a nonconstant
irreducible \(C\in\Q[X,Y]\) such that
\[
  u\le n/10,\qquad w\le a/10,\qquad
  |Z_C|\ge\tfrac{7}{20}(nw+au).
\]
Every \(G\in I\) with \(\deg_X G\le n/4\) and \(\deg_Y G\le a/4\)
is divisible by \(C\).
\end{proposition}

\begin{proof}
Since \((1+\lfloor n/10\rfloor)(1+\lfloor a/10\rfloor)>|Z|\),
there is a nonzero \(F\in I\) of bidegree at most \((n/10,a/10)\).
Process its irreducible factors over \(\Q\) in order, with repetitions.
Starting with \((Z,n,a)\), write \((Z',n',a')\) for the current data.
For a factor \(C\) of bidegree \((u,w)\), put
\(Z''=Z'/\operatorname{Ann}_{Z'}(C)\). Then
\[
 D(n',a';Z')\le D(n',a';Z'_C)+D(n'-u,a'-w;Z'').
\]
Indeed multiplication by \(C\) identifies \(Z''\), as a module, with the kernel of
\(Z'\to Z'_C\) and takes the smaller rectangle into the current one.
Continue with \((Z'',n'-u,a'-w)\). The product of the remaining factors
vanishes in \(Z''\), so the final algebra is zero. Thus at some
step \(D(n',a';Z'_C)>0\). At this step \(n'\ge 9n/10\) and
\(a'\ge 9a/10\), so Lemma~\ref{lem:rectangle} gives
\[
 |Z_C|\ge |Z'_C|\ge \tfrac{9}{20}(nw+au)-2uw
                    \ge \tfrac{7}{20}(nw+au).
\]
If \(C\nmid G\) for a relation as in the statement, the same lemma
would give \(|Z_C|\le(nw+au)/4\).
\end{proof}

We record the lengths needed when the interpolation conditions include
Taylor coefficients. Write \(c_t=\binom{t+1}{2}\) for \(t\ge0\) and
\(x_+=\max(x,0)\).

\begin{lemma}\label{lem:jets}
Let \(P=(\alpha,\beta)\) be algebraic, \(K=\Q(\alpha,\beta)\) and
\(d=[K:\Q]\). For \(t\ge1\), Taylor expansion at \(P\) maps
\(\Q[X,Y]\) onto
\[
 J_t(P)=K[Z_1,Z_2]/(Z_1,Z_2)^t,
 \qquad F\longmapsto F(\alpha+Z_1,\beta+Z_2).
\]
For any nonzero \(F\in\Q[X,Y]\) let \(m=\ord_P F\) be the least total
degree of a nonzero term in this expansion before truncation. Then
\[
 |J_t(P)|=d c_t,\qquad
 |J_t(P)/(F)|=d\bigl(c_t-c_{(t-m)_+}\bigr)\le dtm.
\]
For \(C\) irreducible as above and \(0\ne G\in\Q[X,Y]\) with \(C\nmid G\),
\[
 d\,\ord_P C\,\ord_P G\le w\deg_X G+u\deg_Y G.
\]
In particular, for \(m=\ord_P C\) we have \(d m(m-1)\le 2uw\).
\end{lemma}

\begin{proof}
After extending scalars to \(\C\), the map is simultaneous Taylor
expansion at the \(d\) distinct conjugates of \(P\). The corresponding
powers of maximal ideals are pairwise comaximal, so surjectivity follows
from the Chinese remainder theorem and descends to \(\Q\).
Orders add under multiplication since the lowest homogeneous parts
multiply. Hence the ideal generated by \(F\) has dimension
\(c_{(t-m)_+}\) over \(K\), giving the length formula.

Put \(m=\ord_P C\) and \(r=\ord_P G\). We may assume \(m,r\ge1\).
In \(J_{m+r}(P)\) the two principal ideals have dimensions \(c_r,c_m\)
over \(K\). The quotient by their sum therefore has rational dimension
at least \(d(c_{m+r}-c_r-c_m)=dmr\). Lemma~\ref{lem:rectangle} bounds
this dimension from above, applied to \(Z=J_{m+r}(P)/(G)\).
Finally take \(G\) to be any nonzero first partial derivative of \(C\).
It has order at least \(m-1\) and strictly smaller total degree than \(C\).
\end{proof}

\section{Short multiples with controlled order}\label{sec:multiples}

We shall need an integral polynomial vanishing at a family of points,
with an upper bound on its order at a further point.  We impose the
vanishing by counting evaluation vectors.  To control the order, we
count how many inputs in a single fibre can have the same Taylor
coefficients.  Throughout this section $P=(\alpha,\beta)$,
$K=\Q(P)$, $d=[K:\Q]$, and $\|F\|_1$ is the sum of the absolute
values of the coefficients of $F$.

\begin{lemma}\label{lem:packing}
Let $\mathcal M$ consist of $N\ge 1$ distinct monomials in $X,Y$ of
partial degrees at most $A,B$, respectively.  On their $\Q$-linear
span let $T$ be evaluation at $Q_i=(x_i,y_i)\in K^2$ for
$1\le i\le s$, where $s\ge 1$.  Put
\[
  H=\max_i\{A h(x_i)+B h(y_i)\},\qquad r=\rk_{\Q} T .
\]
Let $V$ be any $\Q$-linear map on the same domain with
$j=\rk_{\Q}(V|_{\ker T})>0$.  There is an $F\in\Z[X,Y]$ supported on
$\mathcal M$ such that
\[
 TF=0,\qquad VF\ne 0,\qquad
 \log\|F\|_1\le \log N+\frac rj\bigl(\log(3N)+H\bigr).
\]
In particular, taking $V$ to be the identity gives a nonzero
$F\in\ker T\cap\Z[X,Y]$ with $\log\|F\|_1\ll 1+\log N+H$ if
$r\le N/4$. This condition holds whenever $N\ge 4ds$.
\end{lemma}

\begin{proof}
Take all inputs with coefficients in $\{0,\ldots,M\}$, where $M\ge 1$
is an integer.  For each embedding $\sigma\colon K\hookrightarrow\C$
write
\[
 W_{i,\sigma}=\max(1,|\sigma x_i|)^A\max(1,|\sigma y_i|)^B .
\]
Extend each embedding by real linearity to $K\otimes_{\Q}\mathbb R$.
Together these extensions give an injection into $\C^d$ by
separability. Thus $\max_{i,\sigma}(|\sigma z_i|/W_{i,\sigma})$
defines a norm on $(K\otimes_{\Q}\mathbb R)^s$.
The outputs span the real subspace
$(\operatorname{im} T)\otimes_{\Q}\mathbb R$ of dimension $r$.

The outputs have norm at most $NM$.  For two distinct outputs
choose a coordinate $i$ where their difference $z\in K$ is nonzero.
At every finite place $v$ one has
$|z|_v\le\max(1,|x_i|_v)^A\max(1,|y_i|_v)^B$ by integrality of the
coefficients.  Thus the product formula gives
\[
 \prod_\sigma\frac{|\sigma z|}{W_{i,\sigma}}
 \ge \exp\bigl(-d(Ah(x_i)+Bh(y_i))\bigr)\ge e^{-dH}.
\]
The distance between distinct outputs is therefore at least $e^{-H}$.
Comparing volumes of disjoint open balls of radius $e^{-H}/2$ in
their real span bounds the number of outputs by
$(1+2NM e^H)^r\le (3NM e^H)^r$.

Each nonempty fibre of $(T,V)$ in the rational vector space has
dimension $N-r-j$.  Projection onto a suitable set of $N-r-j$
coefficient coordinates is injective there, so it contains at most
$(M+1)^{N-r-j}$ of our inputs. Choose
$M=\lfloor(3N e^H)^{r/j}\rfloor$, so that $(3Ne^H)^r<(M+1)^j$.
Multiplying by $M^r(M+1)^{N-r-j}$ gives
\[
 (3NM e^H)^r(M+1)^{N-r-j}<(M+1)^N .
\]
Thus some fibre of $T$ contains inputs with different images under
$V$.  Their difference $F$ satisfies $\|F\|_1\le NM$.  For the last
assertion use $r\le ds$ and $j=N-r$ for the identity map.
\end{proof}

\newpage
\begin{proposition}\label{prop:multiple}
Let $C\in\Z[X,Y]$ be primitive and irreducible over $\Q$, of
bidegree $(u,w)$ with $u,w\ge 1$.  Suppose that $Q_i=(x_i,y_i)\in K^2$
are finitely many points on $C$ satisfying
\[
 \#\bigcup_i\{\sigma Q_i:\sigma\colon K\hookrightarrow\C\}>20uw .
\]
Put
\[
 \Delta_C=\log(2uw)+\max_i\{u h(x_i)+w h(y_i)\},\qquad
 E=\frac{uw}{d},\qquad J=\max(1,\lfloor\sqrt E\rfloor).
\]
There is a nonzero $G_0\in C\Z[X,Y]$ of partial degrees at most
$10u,10w$ with $\log\|G_0\|_1\ll\Delta_C$.
If $C(P)=0$, there is also a nonzero $G\in C\Z[X,Y]$
with the same degree bounds and
\[
  \log\|G\|_1\ll J\Delta_C,\qquad \ord_P G\ll J .
\]
All implied constants are absolute.  In particular, when
$\Delta_C\ll L=\log d$ the two logarithmic norm bounds are $O(L)$
and $O(JL)$, respectively.
\end{proposition}

\begin{proof}
Let $T$ evaluate the full rectangle of partial degrees at most
$10u,10w$ at all the $Q_i$. Any rational polynomial in the kernel
vanishes at their conjugates. Apply Lemma~\ref{lem:rectangle} to the
coordinate algebra of the reduced union of these conjugates. Its
rational dimension is the number of distinct points, and $C$
vanishes on it. Any nonzero polynomial in the kernel coprime to
$C$ would bound this number by $20uw$, contrary to hypothesis. Thus
\[
 \ker T=\{CD:D\in\Q[X,Y],\ \deg_X D\le 9u,\ \deg_Y D\le 9w\}.
\]
Consequently $N=(10u+1)(10w+1)$ and
$r=N-(9u+1)(9w+1)=19uw+u+w\le N/4$.
Apply Lemma~\ref{lem:packing} with $A=10u$, $B=10w$ and $V$ the
identity. Since $\log(3N)+H\ll\Delta_C$, this gives $G_0$.
Gauss's lemma ensures that
every polynomial in $\ker T\cap\Z[X,Y]$ belongs to $C\Z[X,Y]$.

Now suppose $C(P)=0$ and put $m=\ord_P C$.  By
Lemma~\ref{lem:jets}, $dm(m-1)\le 2uw$, so $m\ll J$.
Let $V$ record the Taylor coefficients at $P$ of total degree
less than $m+J$.  Since orders add under multiplication, $V(CD)=0$
if and only if $D$ vanishes to order at least $J$ at $P$.
Thus $j$ is the rank of the map taking $D$ in the smaller rectangle
to its Taylor coefficients of total degree less than $J$.
We claim that $j\ge uw/(16J)$.

For $E\ge 1$, consider the quotient of the Taylor algebra
\[
 K[Z_1,Z_2]/\bigl((Z_1,Z_2)^J,C(P+Z)\bigr),\qquad Z=(Z_1,Z_2).
\]
It is local with residue field $K$.  By Lemma~\ref{lem:jets} it is a
quotient of $\Q[X,Y]$ via Taylor expansion and has $\Q$-dimension
$d(c_J-c_{(J-m)_+})\ge dJ$. A composition series of the regular
module is a chain of ideals. Each successive quotient is isomorphic
to the residue field $K$ and has rational dimension $d$.
After $J$ steps down this chain we obtain an ideal whose quotient
algebra has rational dimension exactly $dJ$.
The smaller rectangle maps onto this quotient. Indeed, failure of
surjectivity even for partial degrees strictly less than $9u,9w$
would give $dJ\ge 9uw-2uw=7uw$ by Lemma~\ref{lem:rectangle},
whereas $J\le E$ gives $dJ\le uw$.  This map factors through the
Taylor data of $D$, so $j\ge dJ>uw/(4J)$ since $E<4J^2$.

For $E<1$ we have $J=1$.  Restrict $D$ to partial degrees at most
$\lfloor u/4\rfloor,\lfloor w/4\rfloor$.  No nonzero such $D$ is
divisible by $C$, and vanishing at $P$ would give $d$ distinct
common points, exceeding the intersection bound $uw/2$.
Evaluation is therefore injective on this subspace, of dimension
at least $uw/16$.  This proves the claim in both cases.

Finally $r/j\le 21uw\cdot 16J/(uw)=336J$. Applying
Lemma~\ref{lem:packing} with this $V$ gives a single multiple $G$
with both $\log\|G\|_1\ll J\Delta_C$ and $\ord_P G<m+J\ll J$.
\end{proof}

\section{Power maps and sparse multiples}\label{sec:sparse}
We shall construct a multiple of a curve equation in which every
$Y$-exponent is divisible by a prime $q$. Its zero set contains every
rotation of the curve by a $q$-th root of unity. We choose $q$ so that the
rotations have no common components. The same choice principle will
let us preserve the fields of definition of points under power maps.

\begin{lemma}\label{lem:powers}
Let $F=\Q$ or $\Q(X)$ and $[E:F]=b<\infty$.
Except for a set of primes $p$ with $\sum\log p\ll\log(2b)$,
one has $F(\eta^p)=F(\eta)$ simultaneously for every $\eta\in E$.
It suffices to exclude the primes dividing $b$ and those for which $E$
contains a primitive $p$-th root of unity.
\end{lemma}

\begin{proof}
For $\eta\ne0$, let $j=[F(\eta):F(\eta^p)]\le p$.
If $j=p$ then $p\mid b$. Otherwise all relative conjugates of $\eta$
are roots of $T^p-\eta^p$, so the relative norm is $\eta^j\zeta$
with $\zeta^p=1$. Dividing the norm by $\eta^j$ shows that $\zeta\in E$.
For an allowed prime $\zeta=1$, so both $\eta^j$ and $\eta^p$ belong
to the smaller field. Since $\gcd(j,p)=1$ this implies $j=1$.
The product of the distinct prime divisors of $b$ is at most $b$.
The cyclotomic fields for distinct primes have compositum of degree
$\prod(p-1)$ over either ground field, by the cyclotomic degree formula
and pure transcendence in the second case. For the primes of the
second type this product is at most $b$. The estimate follows by
separating $p=2$ and using $p\le(p-1)^2$ for odd primes.
\end{proof}

For a nonzero polynomial $A$ let $m(A)$ denote its logarithmic Mahler
measure, the integral of $\log|A|$ over the compact unit torus with
Haar probability measure. It is additive on products, invariant under
rotations of the variables, and at most $\log\|A\|_1$. It is
nonnegative for nonzero integral polynomials, by Jensen's formula
applied successively to each variable.

Suppose $A\in\Z[X,Y]$ is primitive and irreducible over $\Q$ and has
a zero in $\Gm^2$. Its support is the set of exponent pairs of its
nonzero terms. If this support lies on a line, then, up to a Laurent
monomial,
\begin{equation}\label{eq:line}
 A=f(X^iY^j),\qquad
 (\deg_X A,\deg_Y A)=(\deg f)(|i|,|j|),
\end{equation}
where $(i,j)$ is a primitive integer direction and $f\in\Z[T]$ is
irreducible with $f(0)\ne0$. Indeed the exponents are translates of
integer multiples of this direction. Factorization of $f$ would
induce a factorization in the Laurent ring, and neither coordinate
divides $A$.

If the support spans an affine plane, we use the following consequence
of Amoroso \cite[Theorem~3.5 and Remark~3.6]{Amo}. For any fixed
$\kappa>0$, as $x\to\infty$,
\begin{equation}\label{eq:amoroso}
 \max(\deg_X A,\deg_Y A)\le x^\kappa
 \quad\Longrightarrow\quad
 m(A)\gg_\kappa \frac{(\log\log x)^2}{\log x}.
\end{equation}
Indeed, fix a monomial order and normalize the absolute factors to
have leading coefficient one. They form a single Galois orbit and
have identical supports. If one component were a translate of a
subtorus, its equation would be a binomial up to a monomial factor.
All factors would then have support on parallel lines, forcing the
support of the product onto one line. Thus each component has finite
stabilizer. For a component of maximum partial degree $D_1$, the
cited theorem bounds its normalized height below by
\[
 \frac{\bigl(\log(2\log(4D_1))\bigr)^2}{12544\log(4D_1)}.
\]
By the cited remark this height is at most the normalized height of
the whole curve. In the hypersurface formula for the latter, each
finite-place Gauss norm of $A$ is one by primitivity, leaving exactly
$m(A)$ at infinity. Since $D_1\le x^\kappa$, eventual monotonicity
and positivity in bounded degree give \eqref{eq:amoroso}.

\begin{lemma}\label{lem:sparse}
Let $A$ have two-dimensional support as above and bidegree $(u,w)$.
Let $Q_i=(x_i,y_i)\in K^2$, $1\le i\le s$, lie on $A=0$, with
$D_0$ distinct points among all their conjugates. Let $q$ be a prime
such that the $w$ roots of $A(X,Y)$ over $\overline{\Q(X)}$ have
distinct $q$-th powers. For positive integers $M,N$ suppose
\[
 wM+uN<D_0,\qquad
 B_q=(M+1)(1+\lfloor N/q\rfloor)\ge4ds.
\]
Then
\[
 q\,m(A)\ll 1+\log B_q+\max_i\bigl(M h(x_i)+N h(y_i)\bigr).
\]
The primes failing the distinctness condition have sum of logarithms
$O(\log(2w))$.
\end{lemma}

\begin{proof}
Let $\rho_1,\ldots,\rho_w$ be the roots of $A(X,Y)$ in
$\overline{\Q(X)}$. They are distinct, nonzero and conjugate over
$\Q(X)$. Apply Lemma~\ref{lem:powers} to the degree-$w$ extension
$\Q(X)(\rho_1)/\Q(X)$. For every allowed $q$, the element $\rho_1^q$
still has degree $w$, so its conjugates $\rho_1^q,\ldots,\rho_w^q$
are distinct. This gives the asserted bound on exceptional primes.

Use Lemma~\ref{lem:packing} on the $B_q$ monomials $X^iY^{qj}$ with
$0\le i\le M$ and $0\le qj\le N$. The evaluation map has rank at most
$ds\le B_q/4$. Hence we obtain a nonzero $G=F(X,Y^q)$ with integral
coefficients, vanishing at the points, with $\log\|G\|_1$ bounded by
a constant times the asserted right-hand side. Since its coefficients
are rational, $G$ vanishes at all $D_0$ points. The intersection
bound in Lemma~\ref{lem:rectangle}, applied to the reduced union of
these conjugates, gives $A\mid G$.

As $G(X,\zeta Y)=G(X,Y)$ for $\zeta^q=1$, every $A(X,\zeta Y)$ divides
$G$. The rotations are pairwise coprime. A common root of two rotations
over $\overline{\Q(X)}$ would yield distinct roots of $A$ with the
same $q$-th power. A common factor in $\overline{\Q}[X]$ is also
impossible, since the coefficients of $A$ as a polynomial in $Y$
generate the unit ideal in $\Q[X]$.

The product of the rotations has Galois-invariant algebraic integer
coefficients and hence lies in $\Z[X,Y]$. To check primitivity,
reduce modulo any prime of the cyclotomic integer ring. The
reduction of $A$ is nonzero, and each $\zeta$ remains a unit, even
above $q$. Thus every rotation, and hence their product, survives
reduction. The quotient of $G$ by this product is Galois-invariant,
so it has rational coefficients, and Gauss's lemma makes them
integral. Thus $q\,m(A)\le m(G)\le\log\|G\|_1$.
\end{proof}

\begin{corollary}\label{cor:point}
Let $A(P)=0$ with $A$ as in Lemma~\ref{lem:sparse}. Along any sequence
for which $T=d/(uw)$ satisfies $T/\log(2w)\to\infty$, we have
\begin{equation}\label{eq:point}
 m(A)\ll \frac{\log d}{T}+u h_1+w h_2 .
\end{equation}
\end{corollary}

\begin{proof}
The prime number theorem and the exceptional prime bound give an
admissible $q$ in $(T/512,T/256)$ for large $T$. Take
$M=\lfloor d/(4w)\rfloor$, $N=\lfloor d/(4u)\rfloor$.
Then $wM+uN\le d/2$. Since $q$ is an integer,
\[
 1+\lfloor N/q\rfloor=1+\lfloor d/(4uq)\rfloor>d/(4uq).
\]
Together with $M+1>d/(4w)$ this gives
$B_q>d^2/(16uwq)>16d$, with $\log B_q=O(\log d)$.
Apply the lemma to $P$ alone, with $D_0=d$, and divide by $q$.
\end{proof}

\section{A determinant comparison for simultaneous interpolation}
\label{sec:determinants}

Let \(P=(\alpha,\beta)\), \(K=\Q(P)\), \(d=[K:\Q]\), and write
\(h_1=h(\alpha)\), \(h_2=h(\beta)\).  For a set \(S\) of \(s\) rational
primes and an integer \(t\ge 1\), consider the map
\[
\begin{aligned}
  \mathcal E_{t,S}\colon \Q[X,Y]&\longrightarrow
  K[Z_1,Z_2]/(Z_1,Z_2)^t \times \prod_{p\in S} K,\\
  F&\longmapsto \bigl(F(P+Z)\bmod (Z_1,Z_2)^t,(F(P^p))_{p\in S}\bigr),
\end{aligned}
\]
where \(Z=(Z_1,Z_2)\) and \(P^p=(\alpha^p,\beta^p)\).
The first component records the Taylor coefficients of total order less
than \(t\).  Write \(c_j=\binom{j+1}{2}\) for \(j\ge 0\), so the target has
dimension \(D=d(c_t+s)\) over \(\Q\).

The comparison below will be used twice. Taking \(k=t\) gives the
ordinary interpolation determinant. When \(k<t\), a polynomial
vanishing at the powers supplies \(d c_{t-k}\) independent columns
in the Taylor component. Their shifts reduce the coefficient of
\(\log(N_1N_2)\) from \(\binom{t+1}{3}\) to at most \(kt^2/2\).

\begin{lemma}\label{lem:determinant}
Let \(N_1,N_2\ge 1\) be integers.  Suppose the images under
\(\mathcal E_{t,S}\) of the monomials \(X^iY^j\) with \(0\le i\le N_1\),
\(0\le j\le N_2\) span the target over \(\Q\).  Let \(0\le k\le t\)
be an integer with \(s+c_t-c_{t-k}\ge 4t\).
If \(k<t\), suppose there is a nonzero \(G\in\Z[X,Y]\) of partial degrees
at most \(N_1,N_2\) such that
\[
  \ord_P G=k,\qquad G(P^p)=0\quad(p\in S).
\]
In this case put \(H=\log\|G\|_1\), where the norm is the sum of the
absolute values of the coefficients.  For \(k=t\) put \(H=0\), with
no hypothesis on \(G\).  Set
\[
  A=\binom{t+1}{3}-\binom{t-k+1}{3},\qquad
  B=c_t+\sum_{p\in S}p,\qquad U_*=N_1h_1+N_2h_2 .
\]
Then
\begin{equation}\label{eq:determinant}
  t\sum_{p\in S}\log p
  \le \frac{D}{2d}\log D + A\log(N_1N_2)
       +c_{t-k}H + B U_* + t(h_1+h_2).
\end{equation}
In particular, \(A\log(N_1N_2)\le kt^2\log M\) for
\(M=\max(2,N_1,N_2)\).
\end{lemma}

\begin{proof}
\emph{Choice of columns.}
Fix an integral basis \(\omega_1,\ldots,\omega_d\) of \(\cO_K\).
Start with the \(d c_{t-k}\) columns
\[
  \bigl(\omega_\nu Z_1^i Z_2^j G(P+Z)\bmod (Z_1,Z_2)^t,\,0\bigr),
  \qquad i,j\ge 0,\quad i+j<t-k,\quad 1\le \nu\le d .
\]
This family is empty for \(k=t\).  Otherwise, multiplication by
\(G(P+Z)\) is injective on polynomials of total degree less than
\(t-k\) after reduction modulo \((Z_1,Z_2)^t\), since the orders of
nonzero power series add under multiplication.  Thus the displayed
columns are independent over \(\Q\).  Complete them to a basis of the
target using images of the given monomials.  Replace each \(K\)-coordinate
by its values under all \(d\) embeddings \(\sigma\colon K\hookrightarrow\C\),
counting both members of each complex conjugate pair.  Let \(\mathcal L\)
be the logarithm of the absolute determinant of the resulting matrix.

\emph{The ambient lattice.}
Let \(\Delta_K=|\operatorname{disc} K|\), and let \(\mathfrak b_1,\mathfrak b_2\)
be the denominator ideals of \(\alpha,\beta\), respectively.  Thus for
\(\gamma=\alpha,\beta\) the corresponding ideal consists of the
\(x\in\cO_K\) with \(x\gamma\in\cO_K\).  Put
\(\mathfrak b=\mathfrak b_1^{N_1}\mathfrak b_2^{N_2}\).
All the columns belong to
\[
   \Lambda=(\mathfrak b^{-1})^{c_t}\times
             \prod_{p\in S}\mathfrak b^{-p}.
\]
Indeed the Taylor coefficients involve integral binomial coefficients
and powers of the coordinates of \(P\) within the given degree bounds.
More explicitly, for \(0\le a\le N_1\) and \(0\le b\le N_2\),
\(\mathfrak b\alpha^a\beta^b\subseteq\cO_K\) and
\(\mathfrak b^p\alpha^{pa}\beta^{pb}\subseteq\cO_K\). Multiplication
by \(\omega_\nu\) preserves the first inclusion, and
\(Z_1^iZ_2^j\) only shifts the indices of the Taylor coefficients.
In the embedding coordinates the absolute determinant of a
\(\Z\)-basis of a fractional ideal \(\mathfrak a\) is
\(\sqrt{\Delta_K}\,\mathrm N\mathfrak a\), by the discriminant formula
for \(\cO_K\) and change of index. We retain both complex rows for
each conjugate pair, so there is no factor of \(2\) per pair. Thus
the log determinant of
\(\Lambda\) is
\[
  \frac{c_t+s}{2}\log\Delta_K-B\log\mathrm N\mathfrak b .
\]

\emph{Local congruences.}
For \(p\in S\), call a place \(v\mid p\) good if \(K_v/\Q_p\) is
unramified and \(\alpha,\beta\in\cO_v\).  Write \(d_v=[K_v:\Q_p]\).
At a good place let \(\varphi_v\) be the automorphism of \(K_v/\Q_p\)
inducing the \(p\)-power map on the residue field.  Then
\[
  e=(e_1,e_2)=\varphi_v^{-1}(P^p)-P\in (p\cO_v)^2 .
\]
For every column, with Taylor coordinates \(u_{i,j}\) and value
coordinate \(u_p\), we have
\[
   \varphi_v^{-1}(u_p)\equiv
      \sum_{i+j<t}u_{i,j}e_1^i e_2^j\pmod{p^t\cO_v}.
\]
For ordinary columns this follows by Taylor expansion. For an added
column the value coordinate \(u_p\) is zero. Before truncation the
Taylor side evaluates to
\[
  \omega_\nu e_1^i e_2^j G(P+e)
    =\omega_\nu e_1^i e_2^j\varphi_v^{-1}\bigl(G(P^p)\bigr)=0,
\]
since \(G\) has coefficients in \(\Z\) and \(G(P^p)=0\). The Frobenius
automorphism need not fix \(\omega_\nu\). In both cases the terms of
total degree at least \(t\) lie in \(p^t\cO_v\).

These congruences cut out a sublattice of \(\Lambda\) of index
\(\prod_{p\in S}\prod_{v\mid p,\,v\text{ good}}p^{td_v}\).
Indeed, the differences of the two sides define a homomorphism
from \(\Lambda\) to the product of the groups \(\cO_v/p^t\cO_v\),
each of cardinality \(p^{td_v}\). At a good place all coordinates
are integral. To see surjectivity, set every Taylor coordinate to
zero and vary \(u_p\) in \(\cO_K\subseteq\mathfrak b^{-p}\).
The Chinese remainder theorem gives all residues at the good places
over \(p\), and each \(\varphi_v^{-1}\) permutes these residues in
its own factor. The coordinates for different \(p\) vary independently.
The excluded places satisfy
\begin{equation}\label{eq:bad}
   \sum_{p\in S}\ \sum_{\substack{v\mid p\\ v\text{ bad}}}
       d_v\log p
   \le 2\log\Delta_K + d(h_1+h_2).
\end{equation}
In fact, at a ramified place of ramification index \(e_v\) and
residue degree \(f_v\), the different exponent is at least
\(e_v-1\ge e_v/2\).  Its contribution to \(\log\Delta_K\) is therefore
at least \(e_v f_v\log p/2\).  At each remaining bad place,
\(d_v=f_v\) and the prime ideal divides \(\mathfrak b_1\mathfrak b_2\),
whose log norm is at most \(d(h_1+h_2)\).

\emph{Removing the integral basis.}
For \(k<t\), put \(\Omega=(\sigma(\omega_\nu))_{\sigma,\nu}\) and write
\(g_{r,m}\) for the coefficient of \(Z_1^r Z_2^m\) in \(G(P+Z)\),
taking it to be zero for negative indices. For each shift \((i,j)\),
multiply the corresponding block of \(d\) added columns on the right
by \(\Omega^{-1}\). In Taylor row \((r,m,\sigma)\) the new column
indexed by the embedding \(\tau\) has entry
\[
 \sum_{\nu=1}^d \sigma(\omega_\nu g_{r-i,m-j})
      (\Omega^{-1})_{\nu,\tau}
    =\sigma(g_{r-i,m-j})\,\delta_{\sigma,\tau}.
\]
Thus each new column is supported on a single embedding. Since
\(|\det\Omega|=\sqrt{\Delta_K}\), the new log determinant is
\(\mathcal L'=\mathcal L-\tfrac12 c_{t-k}\log\Delta_K\).
For \(k=t\) the same identity holds with \(\mathcal L'=\mathcal L\).
The original columns span a full sublattice of the congruence lattice.
Using \(\sum_{v\mid p}d_v=d\) and \eqref{eq:bad} gives
\[
  \mathcal L'\ge dt\sum_{p\in S}\log p - dt(h_1+h_2)
    -B\log\mathrm N\mathfrak b
    +\left(\frac{s+c_t-c_{t-k}}2-2t\right)\log\Delta_K .
\]
The last term is nonnegative by hypothesis.

\emph{Archimedean estimate.}
Put \(W_\sigma=\max(1,|\sigma\alpha|)^{N_1}
\max(1,|\sigma\beta|)^{N_2}\).  For each \(\sigma\), divide the Taylor
row of index \((r,m)\) by \(N_1^rN_2^m W_\sigma\) and the row at
\(P^p\) by \(W_\sigma^p\).  Every entry of an ordinary column now has
absolute value at most \(1\).  Multiply each transformed added column
of shift \((i,j)\) by \(N_1^iN_2^j\).  Its entry in a Taylor row is
zero unless \(r\ge i\) and \(m\ge j\).  In that case the Taylor
coefficient of \(G\) has index \((r-i,m-j)\), so the product of
binomial factors is at most \(N_1^{r-i}N_2^{m-j}\).
Thus every entry of this column is bounded by \(\exp H\).

For \(q\ge0\), let \(a_q=\sum_{i+j<q} i=\sum_{i+j<q}j=\binom{q+1}{3}\).
Dividing the rows reduces \(\mathcal L'\) by
\(d a_t\log(N_1N_2)+B\sum_\sigma\log W_\sigma\)
in total. Rescaling the added columns restores
\(d a_{t-k}\log(N_1N_2)\). Thus the net coefficient of
\(d\log(N_1N_2)\) is \(a_t-a_{t-k}=A\).
The scaled ordinary columns have Euclidean norm at most \(\sqrt D\),
and each of the \(d c_{t-k}\) scaled added columns has norm at most
\(e^H\sqrt D\). Hadamard's inequality now gives
\[
   \mathcal L'\le \frac D2\log D + dA\log(N_1N_2)
       +d c_{t-k}H+B\sum_\sigma\log W_\sigma .
\]
Combining the two estimates and using
\(\log\mathrm N\mathfrak b+\sum_\sigma\log W_\sigma=dU_*\)
proves \eqref{eq:determinant}.  Finally,
\(A=\sum_{j=t-k}^{t-1}\binom{j+1}{2}\le kt^2/2\), as required.
\end{proof}

\section{Proof of Theorem \texorpdfstring{\ref{thm:product}}{A}}\label{sec:proof}

\subsection{A rectangle and a set of primes}
Suppose that the asserted uniform bound fails. Choose a sequence of
multiplicatively independent pairs $P=(\alpha,\beta)$ with
$d=[\Q(P):\Q]\to\infty$ on which
\[
 L=\log d,\qquad \ell=\log L,\qquad R=L/\ell,\qquad
 \delta=d h_1h_2R^8\longrightarrow0 .
\]
All limits in this section are taken along this sequence unless we
explicitly pass to a subsequence. Applying \eqref{eq:dob} to each
coordinate and using the definition of $\delta$ gives
\[
 (dR^3)^{-1}\ll h_i\ll\delta R^{-5}.
\]
We choose positive integers $n,a$ such that, with $U=nh_1+ah_2$,
\begin{equation}\label{eq:width}
 n,a\ge R^3,\quad U=o(R^{-2}),\quad
 na=g d R^3,\quad g/R\longrightarrow\infty,\quad \log(na)=L+O(\ell).
\end{equation}
Start with $n=\lfloor\delta^{1/4}/(R^2 h_1)\rfloor$ and
$a=\lfloor\delta^{1/4}/(R^2 h_2)\rfloor$. Regardless of the ratio of
the heights, both side lengths are $\gg\delta^{-3/4}R^3$ and
$O(dR)$. Thus $U\le 2\delta^{1/4}R^{-2}$ and
$na\sim dR^4/\sqrt{\delta}$. To control $\log(na)$, replace $n$
by $\lfloor dR^5/a\rfloor$ if $na>dR^5$. This only decreases $U$.
Since $a=O(dR)$, the new $n$ is $\gg R^4$ and the new area is
$dR^5+O(a)\sim dR^5$. In either case $na/(dR^4)\to\infty$, as required.

Set $t=\lfloor R\rfloor$ and take
\[
 S=\{p\le 3R^2L:\ p\ \text{prime},\ p\nmid d,\ 
                 K\ \text{contains no primitive }p\text{-th root of unity}\}.
\]
By Lemma~\ref{lem:powers}, $\Q(\eta^p)=\Q(\eta)$ for all $\eta\in K$
and $p\in S$. In particular $\Q(P^p)=K$.
The omitted primes have total logarithm $O(L)$, so the prime number
theorem gives
\begin{equation}\label{eq:primes}
 |S|\sim R^3,\qquad \sum_{p\in S}\log p\sim3R^2L,\qquad
 \sum_{p\in S}p=O(R^5L).
\end{equation}
Here $\log(3R^2L)\sim3\ell$. The conjugates of $P$ and of the various
$P^p$ form disjoint sets of size $d$, since the first coordinates of
different powers have different heights.

\subsection{Excluding small curves through the original point}
For a nonconstant polynomial $F$ of partial degrees $v,z$ put
\[
 b(F)=\frac{nz+av}{d},\qquad
 \frac vn+\frac za=\frac{b(F)}{gR^3},\qquad
 \frac{vz}{d}\le\frac{b(F)^2}{4gR^3}.
\]
The following uniform exclusion will be used several times.
\begin{equation}\label{eq:exclusion}
 \min_{\substack{F\in\Q[X,Y]\ \mathrm{irreducible}\\ F(P)=0}}
       \frac{b(F)}{R}\ \longrightarrow\ \infty .
\end{equation}
Otherwise there is a subsequence with an irreducible $F$ through each
$P$ satisfying $b(F)=O(R)$. Scale each $F$ to be primitive integral.
Then
\[
 v h_1+z h_2\ll U/(gR^2)=o(R^{-4}/g),\qquad vz/d\ll 1/(gR).
\]
In the line case \eqref{eq:line}, $\eta=\alpha^i\beta^j$ is non-torsion,
$f(\eta)=0$, and
$v h_1+z h_2\ge(\deg f)h(\eta)\gg R^{-3}$ by \eqref{eq:dob}.
Otherwise $T=d/(vz)\gg gR$, so $T/R^2\to\infty$.
Since $v,z\le d^{O(1)}$ and $R^2/L\to\infty$, Corollary~\ref{cor:point}
applies and yields
\[
 m(F)\ll L/T+vh_1+zh_2=o(\ell/R),
\]
contradicting \eqref{eq:amoroso} with $x=d$, since $L/R^2=\ell/R$.
This proves \eqref{eq:exclusion}.

For every fixed $\lambda>0$, let
$n_0=\lfloor\lambda n/R\rfloor$ and $a_0=\lfloor\lambda a/R\rfloor$.
Evaluation at $P$ maps $V(n_0,a_0)$ onto $K$ for large $d$.
Indeed $n_0a_0/d\asymp gR\to\infty$. Failure of surjectivity would
give, by Proposition~\ref{prop:extract} applied to the field quotient
$K$, an irreducible $F$ through $P$ with $n_0z+a_0v\ll d$. Since
$n_0\sim\lambda n/R$ and $a_0\sim\lambda a/R$, this gives
$b(F)=O_\lambda(R)$, contrary to \eqref{eq:exclusion}.

Taking $\lambda=1$ and choosing $d$ monomials whose values form a
basis of $K$, we obtain
\begin{equation}\label{eq:disc}
 \log|\operatorname{disc}K|=O(dL).
\end{equation}
Indeed, let $\mathcal L_0$ be the logarithm of the absolute determinant
of the matrix of their embeddings. In the notation of
Lemma~\ref{lem:determinant}, the values span a full sublattice of
$\mathfrak b_1^{-n_0}\mathfrak b_2^{-a_0}$. The ideal determinant
formula and Hadamard's inequality applied to the rows give
\[
 \tfrac12\log|\operatorname{disc}K|-d(n_0h_1+a_0h_2)
 \le\mathcal L_0\le \tfrac12dL+d(n_0h_1+a_0h_2).
\]

\subsection{The first determinant and the obstructing curve}
Let $Z$ be the target algebra of $\mathcal E_{t,S}$ in
Section~\ref{sec:determinants}. The disjointness of the conjugate
sets and the Chinese remainder theorem, as in Lemma~\ref{lem:jets},
make this a quotient of $\Q[X,Y]$ of dimension
$D=d(c_t+|S|)\sim dR^3$.

For all sufficiently large $d$, the map from $V(n,a)$ to $Z$ fails
to be surjective. Indeed, surjectivity along a subsequence would allow
us to apply
Lemma~\ref{lem:determinant} with $N_1=n-1$, $N_2=a-1$ and $k=t$.
This case requires no auxiliary multiple. The size condition holds
by \eqref{eq:primes}. Divide
\eqref{eq:determinant} by $R^3L$. Its left side tends to $3$.
The first two terms on the right tend to $1/2$ and $1/6$,
respectively, by \eqref{eq:width}. The remaining terms tend to zero
since $B=O(R^5L)$ and $U_*\le U=o(R^{-2})$. This is impossible.

As $na/D\to\infty$, Proposition~\ref{prop:extract} gives a primitive
integral $C$, irreducible over $\Q$, with partial degrees $u,w$.
Putting $b=b(C)$, we have
\begin{equation}\label{eq:extract}
 |Z_C|\ge \tfrac7{20}db,\qquad
 b\ll R^3,\qquad
 \frac un+\frac wa=\frac{b}{gR^3},\qquad
 E=\frac{uw}{d}\le\frac{b^2}{4gR^3}.
\end{equation}
The Taylor algebra contributes nothing to $|Z_C|$ when $C(P)\ne0$.
Along any subsequence on which $C(P)=0$, we have $b/R\to\infty$ by
\eqref{eq:exclusion}. Lemma~\ref{lem:jets} bounds the order of $C$ at
$P$ by $O(1+\sqrt E)$, so the Taylor contribution is
\[
 O\bigl(dR(1+\sqrt E)\bigr)
      =O\bigl(dR+db/\sqrt{gR}\bigr)=o(db).
\]
Each remaining factor contributes $d$ precisely when $C(P^p)=0$.
It follows in both cases that
\[
 \#\{p\in S:C(P^p)=0\}\ge (7/20-o(1))b\ge b/3.
\]

If $C$ has support on a line, write it as in \eqref{eq:line}.
The non-torsion number $\eta=\alpha^i\beta^j$ can satisfy
$f(\eta^p)=0$ for at most one $p$, since all roots of $f$ have the
same height. Hence $b\le3$, and for the prime in question
$\deg f=[\Q(\eta^p):\Q]=[\Q(\eta):\Q]$. Consequently
\[
 R^{-3}\ll(\deg f)h(\eta)
 \le u h_1+w h_2\le\frac{3U}{gR^3},
\]
a contradiction. The equality of the two degrees avoids a factor $p$
in this estimate.

\subsection{Few powers on the curve}
We now have $u,w\ge1$ and two-dimensional support. Choose a subset
$S'\subseteq S$ of size $s=\lceil b/3\rceil$ with $C(P^p)=0$ for
every $p\in S'$. If $s/R^2$ does not tend to infinity, then it is
bounded along some subsequence. On this subsequence put
\[
 Y_0=R^2\min\{\sqrt{g/R},\sqrt R\}.
\]
Then $R^2=o(Y_0)$, $Y_0=o(gR)$ and $Y_0\le R^{5/2}$.
The prime number theorem and Lemma~\ref{lem:sparse} give an
admissible prime $Y_0<q<2Y_0$, since $\log(2w)=O(L)=o(Y_0)$.

To apply Lemma~\ref{lem:sparse} to the selected powers, take
$M=\lfloor n/4\rfloor$, $N=\lfloor a/4\rfloor$, and $D_0=ds$.
We have $wM+uN\le db/4<ds$. Since $q<2R^{5/2}$ and $a\ge R^3$,
the number of monomials satisfies
\[
 B_q=(M+1)(1+\lfloor N/q\rfloor)\sim \frac{na}{16q},\qquad
 \frac{B_q}{ds}\gg\frac{gR^3}{qs}\gg\frac{gR}{q}\longrightarrow\infty.
\]
Also $\log B_q=O(L)$ and $pU=o(L)$ uniformly in $S$.
We obtain $m(C)\ll L/q=o(\ell/R)$, contrary to \eqref{eq:amoroso}.
We conclude that
\begin{equation}\label{eq:many}
 s/R^2\to\infty,\qquad s\ll R^3,\qquad
 nw+au\asymp ds,\qquad
 E\ll s^2/(gR^3)=o\bigl((s/R^2)^2\bigr).
\end{equation}

\subsection{Forcing the curve through the original point}
The order bound in Proposition~\ref{prop:multiple} requires $C(P)=0$.
To establish this vanishing we use only the first part of that
proposition. By \eqref{eq:many},
\[
 \frac{uw}{ds/R}\ll\frac{s}{gR^2}=o(1),\qquad
 \frac un+\frac wa=O(1/g)=o(1/R).
\]
Thus $ds>20uw$. Moreover $\log(2uw)=O(L)$ and
$p(uh_1+wh_2)\le pU=o(L)$ on $S'$.
Applying the proposition to the selected powers therefore gives a
nonzero $G_0\in C\Z[X,Y]$ of partial degrees at most
$10u,10w$ with $\log\|G_0\|_1=O(L)$.

Put $k'=\ord_P G_0$. We first show that $k'=o(s/R)$.
Factor $G_0$ over $\Q$ and list the factors through $P$ with
multiplicities. For each such irreducible factor $F$ write $v_F,z_F$
for its partial degrees and $m_F$ for its order. If $m_F\ge2$,
Lemma~\ref{lem:jets} gives $d m_F^2/2\le d m_F(m_F-1)\le 2v_Fz_F$.
Thus Cauchy--Schwarz gives
\[
 \sum_{m_F\ge2}m_F
 \le 2\sum_{m_F\ge2}\sqrt{v_Fz_F/d}
 \le 2\sqrt{\frac{(\sum_F v_F)(\sum_F z_F)}{d}}
 \le 20\sqrt E=o(s/R^2).
\]
For any fixed $M>0$, \eqref{eq:exclusion} gives $b(F)\ge MR$ for
every listed factor once $d$ is sufficiently large. Since
$\sum_F b(F)\le 10b\le30s$, there are at most $30s/(MR)$ factors
of order one. Letting $M$ grow shows that their total contribution
is $o(s/R)$. Adding the orders proves the assertion.

Suppose $C(P)\ne0$ along a subsequence. Since $C$ is primitive,
Gauss's lemma gives $G_0=CH_0$ with $H_0$ integral.
Choose a monomial of total degree $k'$ in $G_0(P+Z)$ with nonzero
coefficient $\xi$. Since $\ord_P H_0=k'$, we have
$\xi=C(P)\eta$, where $\eta$ is the corresponding coefficient of
$H_0(P+Z)$. At every good $v\mid p$, $p\in S'$, both coordinates
are integral and
\[
 C(P)^p\equiv C(P^p)=0\pmod{p\cO_v}.
\]
As $v$ is unramified, the quotient by $p\cO_v$ is a field. Thus
$C(P)\in p\cO_v$, and $\eta\in\cO_v$ by integrality of $H_0$.
Hence $\xi\in p\cO_v$ without any size bound on the coefficients
of $H_0$. Summing the
contributions of the good places and using \eqref{eq:bad} and
\eqref{eq:disc}, we find
\[
 h(\xi)=h(\xi^{-1})
 \ge \frac1d\sum_{p\in S'}\sum_{\substack{v\mid p\\v\ \mathrm{good}}}
      d_v\log p
 \ge\sum_{p\in S'}\log p-O(L)\gg s\ell .
\]
Indeed $\sum_{p\in S'}\log p\ge\log(s!)\ge(2-o(1))s\ell$ and
$s\ell/L=s/R\to\infty$. On the other hand, bounding the binomial
coefficients at every embedding and using their integrality at
finite places gives
\[
 h(\xi)\le \log\|G_0\|_1+k'\log(10\max(u,w))+10(uh_1+wh_2)
       =O((1+k')L)=o(s\ell).
\]
This contradiction proves $C(P)=0$.

\subsection{Interpolation on the selected set}
We now show that $\mathcal E_{t,S'}$ is surjective on a rectangle
of partial degrees at most $C_0n,C_0a$ for some fixed $C_0$.
Extending scalars from $\Q$ to $\C$ preserves the rank of the
evaluation map, so we can interpolate at the individual conjugates.
There are $d$ conjugates of $P$ and $ds$ conjugates of the selected
powers.

First, at the conjugates of $P$ we can interpolate simple values
from $V(n_0,a_0)$ with $\lambda=1$. For each conjugate choose a
polynomial taking value one there and zero at the others.
Its $t$-th power vanishes to order at least $t$ at the other
conjugates and is a unit in the chosen Taylor algebra. Multiplying
by the translated monomials of total degree $<t$ therefore spans
all the Taylor data. The partial degrees are $O(n),O(a)$ since
$t\le R$ and $n,a\ge R^3$.

Second, all $ds$ conjugates of the powers are on $C$. They admit
interpolation of values from
$V(\lfloor C_1 n\rfloor,\lfloor C_1 a\rfloor)$ for a sufficiently
large fixed $C_1$. Otherwise Lemma~\ref{lem:rectangle} on their
reduced rational quotient, which is killed by $C$, gives
\[
 ds\ge C_1\max(nw,au)-O(u+w)-2uw.
\]
This is impossible for large fixed $C_1$, since
$\max(nw,au)\ge db/2\sim 3ds/2$ and $u+w\le 2uw=o(ds)$.

Finally, take the conjugates of $P$ together with the conjugates of
any one $P^p$, $p\in S'$. All $2d$ points are on $C$. They admit
interpolation of simple values from $V(n_0,a_0)$ by the same lemma,
since $n_0\ge u$, $a_0\ge w$ and
\[
 \max(n_0w,a_0u)\asymp ds/R,\qquad d+uw=o(ds/R).
\]
Let $W\subset V(n_0,a_0)\otimes_\Q\C$ consist of the polynomials
vanishing at all conjugates of $P$. For each conjugate of a selected
power, evaluation there has a proper kernel in $W$ by the preceding
interpolation. A finite union of proper subspaces cannot cover $W$
over the infinite field $\C$. Choose $B_0\in W$ outside all these
kernels. After interpolating the Taylor data at the conjugates of $P$,
we can correct the values at the remaining points by adding a multiple
of $B_0^t$. Indeed, at those points divide the desired corrections by
the nonzero values of $B_0^t$ and interpolate the quotients by the
second step. This leaves all Taylor data unchanged and adds at most
$tn_0,ta_0$ to the degree bounds in that step.

\subsection{The second determinant}
We can now use the second part of Proposition~\ref{prop:multiple}.
With $J=\max(1,\lfloor\sqrt E\rfloor)=o(s/R^2)$, take a nonzero
$G\in C\Z[X,Y]$ of partial degrees at most $10u,10w$
satisfying
\[
 k=\ord_P G\ll J,\qquad H=\log\|G\|_1\ll JL .
\]
In particular $k=o(R)$ since $s=O(R^3)$, and $G(P^p)=0$ for $p\in S'$.
This $G$ need not coincide with $G_0$.

Apply Lemma~\ref{lem:determinant} with $S'$, increasing $C_0$ if
necessary and rounding $C_0 n,C_0 a$ up to get $N_1,N_2$.
These bounds cover $G$ since $u/n+w/a=o(1/R)$.
Here $k<t$, $s>4t$, $D=d(c_t+s)\sim ds$ and $\log D\sim L$.
Moreover $U_*=O(U)=o(R^{-2})$ and $B=O(R^2+sR^2L)$, so
$B U_*+t(h_1+h_2)=o(sL)$. The two terms involving the Taylor rows
satisfy
\[
 A\log(N_1N_2)+c_{t-k}H
     \ll kR^2L+R^2H\ll JR^2L=o(sL).
\]
Thus \eqref{eq:determinant} gives
\[
 (2-o(1))sL\le t\log(s!)\le t\sum_{p\in S'}\log p
     \le (1/2+o(1))sL.
\]
This last contradiction proves Theorem~\ref{thm:product}.
\hfill$\square$

\subsection*{The origin of the exponent}
It is useful to separate the two scales in \eqref{eq:width}.
The largest prime is of order $R^2L$, so the condition $U=o(R^{-2})$
makes the cost per power $o(L)$. The other condition is on area.
In the case of many powers, \eqref{eq:extract} gives
\[
 \frac{R^2}{s}\sqrt{\frac{uw}{d}}\ll\sqrt{\frac Rg}.
\]
Thus $g/R\to\infty$ suffices for the order and coefficient errors
in the second determinant. The same condition leaves an interval
between $R^2$ and $gR$ for the sparse construction in the case of
few powers. It amounts to $na/(dR^4)\to\infty$.
The area available with each side weighted by the corresponding
height at scale $\varepsilon R^{-2}$ is about
$\varepsilon^2/(R^4 h_1h_2)$. Comparing it with $dR^4$ gives the
parameter $d h_1h_2 R^8$ used at the start of the proof.

\section{Points on curves}\label{sec:curve}
We prove Theorem~\ref{thm:curve}. Write
\[
 L_\omega=\log\omega,\quad \ell_\omega=\log L_\omega,\quad
 R_\omega=L_\omega/\ell_\omega,\quad S_C=u h_1+w h_2 .
\]
The upper bound for $S_C$ in \eqref{eq:curvemain} follows from
$u,w\le\omega$ and $h_i\le h_P$. We first reduce the remaining
inequality to points of controlled degree.

If the support of $C$ lies on a line, write $C$ as in \eqref{eq:line}.
The number $\eta=\alpha^i\beta^j$ is a root of $f$. If it were a
root of unity, every root of $f$ would be a root of unity and each
component of the curve would be a torsion translate. Hence
\[
 S_C\ge(\deg f)h(\eta)\gg R_\omega^{-3}
\]
by \eqref{eq:dob}, since $[\Q(\eta):\Q]=\deg f\le\max(u,w)\le\omega$.

We may therefore assume that $C$ has two-dimensional support, so
$u,w\ge1$. We may also assume $S_C\le R_\omega^{-2}$, since larger
values already give the desired lower bound.

\begin{lemma}\label{lem:pointdegree}
Under these assumptions, $d=[\Q(P):\Q]$ satisfies
$d\ll uw R_\omega^2$ for all sufficiently large $\omega$.
\end{lemma}

\begin{proof}
If the bound fails, take a sequence with $\omega\to\infty$ and
$T=d/(uw)$ such that $T/R_\omega^2\to\infty$.
Since $\log(2w)=O(L_\omega)$ and $R_\omega^2/L_\omega\to\infty$,
we have $T/\log(2w)\to\infty$ as required in
Corollary~\ref{cor:point}. Combining this with \eqref{eq:amoroso}
at $x=\omega$ gives
\[
 \frac{\ell_\omega}{R_\omega}\ll m(C)
 \ll \frac{2L_\omega+\log T}{T}+R_\omega^{-2}
 =o(\ell_\omega/R_\omega).
\]
Indeed $L_\omega/R_\omega^2=\ell_\omega/R_\omega$ and
$(\log T)/T$ decreases for large $T$. This contradiction proves
the lemma.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:curve}]
\emph{Independent coordinates.}
By Lemma~\ref{lem:pointdegree}, $d\ll\omega^2R_\omega^2$, so
$R_d\ll R_\omega$ for large $d$. The arithmetic--geometric mean
inequality and Theorem~\ref{thm:product} give
\[
 \frac{d S_C^2}{4uw}\ \ge\ d h_1h_2\ \gg\ R_\omega^{-8}.
\]
For bounded $d$ both heights have a uniform positive lower bound by
Northcott's theorem, since neither coordinate is torsion. In either
case the lemma gives $S_C^2\gg R_\omega^{-10}$.

\emph{Dependent coordinates.}
The subgroup of $K^\times$ generated by $\alpha,\beta$ has rank one
modulo torsion. Lifting a generator to $\theta\in K^\times$ gives
$\alpha=\zeta_1\theta^i$ and $\beta=\zeta_2\theta^j$, where
$\zeta_1,\zeta_2$ are roots of unity and $\theta$ is non-torsion. Put
\[
 m_C=u|i|+w|j|\ge1,\qquad S_C=m_C h(\theta).
\]
The Laurent polynomial $C(\zeta_1 T^i,\zeta_2 T^j)$ is nonzero.
Otherwise the image of this parametrization would be a torsion
component of the curve. All components are Galois conjugate, which
would make the curve torsion.

Set $F=\Q(\sqrt 2)$ and $E=F(\zeta_1,\zeta_2)$. The extension $E/F$
is abelian, as it is obtained by adjoining roots of unity.
The exponents of the specialization lie in an interval of length
at most $m_C$. Clearing its lowest power thus gives a nonzero
polynomial over $E$ of degree at most $m_C$ vanishing at $\theta$.
Also $\theta\in K$, so
\[
 D_E=[E(\theta):E]\le\min(m_C,d).
\]
We use the unconditional relative height bound of Amoroso and
Delsinne \cite[Theorem~1.3]{AmoDel}, which refines the relative
estimate of Amoroso and Zannier \cite{AZ}. Our base field $F$ has
degree $2$ and discriminant $8$, so the implied constant is absolute.
We obtain
\[
 S_C\ \ge\ D_E h(\theta)
 \ \gg\ \frac{(\log\log(5D_E))^3}{(\log(2D_E))^4}
 \ \gg\ \frac{\ell_\omega^3}{L_\omega^4}
 \ \gg\ R_\omega^{-5}.
\]
Here we used $D_E\ll\omega^2R_\omega^2$ and eventual monotonicity,
with the positive minimum over bounded $D_E$ handled separately.
The last comparison follows from $L_\omega/\ell_\omega^2\to\infty$.
\end{proof}

\begin{remark}
One can strengthen the dependent case to $S_C\gg R_\omega^{-4}$
using Rovera's preprint \cite[Theorem~1.2]{Rov}. Indeed, the same
specialization gives $[\Qa(\theta):\Qa]\le\min(m_C,d)$, and that
estimate has a fourth power of the iterated logarithm in the
numerator. The proof above uses only the published estimate over
the fixed quadratic base field.
\end{remark}

\section*{Acknowledgment}
\hypertarget{ai-use}{The AI model} \mbox{GPT-6.3 Astra} (OpenAI), used
through Codex, played the central role in developing the proofs in this
paper. The author, shou, directed the research and used \mbox{ChatGPT Pro},
\mbox{Claude Code} and Gemini to check the arguments and references.
\mbox{GPT-6.3 Astra} wrote the manuscript and revised it in light of
these checks.

\smallskip
\noindent This preprint has not undergone independent peer review or
formal verification.

\medskip
\noindent The paper and its \LaTeX{} source are available under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}